\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage{amsmath,amssymb}
\usepackage[textwidth=160mm,textheight=249mm,centering]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{thm}{Theorem}

\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}

\theoremstyle{definition}

\allowdisplaybreaks

\usepackage{mathtools,microtype}

\newcommand{\arc}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\zd}[1]{\href{https://doi.org/10.5281/zenodo.#1}{doi:10.5281/zenodo.#1}}
\title[Minimax Shapley estimation]{Optimal coalition samples for minimax Shapley estimation with noisy size averages}
\author{Eren Ercan}
\thanks{\href{mailto:eren321@gmail.com}{\texttt{eren321@gmail.com}}}
\date{2 January 2027}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Optimal coalition samples for minimax Shapley estimation with noisy size averages},pdfkeywords={Shapley value, minimax estimation, optimal recovery, cyclic design, coalition sampling, submodular function}}
\begin{document}
\begin{abstract}
For one uncertain coalition size and every budget of distinct queries, we determine the minimax largest-player error and construct an optimal sample. The design problem reduces to a degree test using sums of upper intersection counts. The value can be computed in polynomial time even for binary budgets. Below an aggregate noise threshold, deliberately unequal degrees can strictly improve on balanced cyclic samples. For multiple sizes we give the error matrix for every design under a joint quadratic budget with unrestricted layer means. We prove matching lower bounds against deterministic adaptive queries and give an identifiability criterion for submodular games with prescribed averages.
\end{abstract}
\maketitle
\section{What does one noisy layer average buy?}
Write $h_k$ for the mean of a real game $f$ on the $L_k=\binom nk$ coalitions of size $k$, and $g_S=f(S)-h_k$. The endpoint values are known. For $0<k<n$ put
\[
 u_S=\mathbf1_S-(k/n)\mathbf1,\qquad
 c_k=\frac{n}{L_k k(n-k)},\qquad P=I-\mathbf1\mathbf1^\top/n .
\]
Grouping the Shapley formula \cite{S} by coalitions gives
\begin{equation}\label{eq:sh}
 \phi=\frac{h_n-h_0}{n}\mathbf1+\sum_{k=1}^{n-1} c_k\sum_{|S|=k} u_S g_S .
\end{equation}
Indeed a coalition contributes $1/(kL_k)$ to the coefficient of a member and $-1/((n-k)L_k)$ for a nonmember. Thus common layer shifts have no interior contribution, but measurement of the shifts can still change the optimal queries.

Observe $z_k=h_k+e_k$ and $y_S=f(S)+\xi_S$ on a set $\mathcal Q_k$ of $q_k$ distinct size-$k$ coalitions. The deterministic model is
\begin{equation}\label{eq:ell}
 \sum_{k=1}^{n-1}\left(
 \frac{\sum_{|S|=k}g_S^2}{b_k^2}+
 \frac{e_k^2}{\tau_k^2}+
 \frac{\sum_{S\in\mathcal Q_k}\xi_S^2}{\sigma_k^2}\right)\le1,\qquad
 \sum_{|S|=k}g_S=0.
\end{equation}
A zero scale forces the corresponding entries to vanish. Means are free real nuisance parameters. There is no sampling law or independence assumption. The scales price energy in one shared budget, so they are not separate coordinatewise error bars. A layer with $b_k=0$ can be dropped.

Theorem~\ref{th:all} solves the single-layer design problem at every budget. We begin with a closed formula illustrating the transition. Suppose only the middle layer $k=n/2$ is uncertain and write $L,b,\sigma,\tau,q$ without subscripts. Compare all deterministic experiments observing the aggregate and querying $q$ distinct values, possibly sequentially. Loss is the largest absolute player error.
\begin{thm}[Transition on the middle layer]\label{th:middle}
Let $n=2k\ge4$, $1\le q\le k+1$, and set
\[
 d_0=b^2+\sigma^2,\quad \zeta=\tau^2-b^2/L,\quad
 B=c_k^2\left(\frac{b^2 L}4-\frac{b^4 q}{4d_0}\right),\quad
 J=\frac{c_k^2 b^4\zeta}{d_0(d_0+q\zeta)}.
\]
The squared minimax error equals
\[
 B+J\begin{cases}
 0 &\zeta\ge0,\ q\text{ even},\\
 1/4 &\zeta\ge0,\ q\text{ odd},\\
 1/4 &\zeta<0,\ q=1,\\
 (q/2-1)^2 &\zeta<0,\ q\ge2.
 \end{cases}
\]
Above the threshold use complementary pairs and one extra coalition for odd $q$. Below it take a common $(k-1)$-set and $q$ distinct one-player extensions. For $\zeta<0$ and even $q\ge4$ the latter strictly improves on every balanced sample of the same size.
\end{thm}
For instance with eight players one can query the four cyclic translates of $\{1,2,5,6\}$, or query $\{1,2,3,j\}$ for $4\le j\le7$. The risk difference in squared units is $-J$ in favor of the latter below the threshold. The gain comes from leaving no player with precisely average incidence. It persists for positive sample noise.

Zhou, Mee, Zhou and Zheng \cite[Theorem 6]{Z} establish identical posterior variances for cyclic designs under their Bayesian model and full-rank condition. Equality by symmetry does not by itself decide minimax design in \eqref{eq:ell}. Ercan \cite[Theorems C and D]{A} identifies the affine hull and noiseless query complexity at a fixed submodular size profile. Below we give radii at intermediate budgets. The underlying Hilbert-space principle is classical optimal recovery. See also Foucart and Liao \cite[Theorem 1]{F} for the more general problem of intersecting ellipsoids. We derive the design-dependent term, optimize it and give matching adversaries.

\section{The error matrix}
For each layer suppress subscripts and let $U$ have columns $u_S$ on the queried set, $V$ on the entire layer. Write $v=U\mathbf1$, $d_0=b^2+\sigma^2$, $\zeta=\tau^2-b^2/L$ and
\[
 M=d_0 I_q+\zeta\mathbf1\mathbf1^\top,\qquad
 K_k=c_k^2(b^2 VV^\top-b^4 U M^\dagger U^\top),\qquad K=\sum_k K_k.
\]
Use the Moore--Penrose inverse and an empty second term if $q=0$.
\begin{thm}[All linear contrasts and adaptive lower bound]\label{th:error}
One estimator minimizes worst error for every linear contrast and every output norm simultaneously. It is
\[
 \widehat\phi=\frac{h_n-h_0}{n}\mathbf1+
       \sum_k c_k b_k^2 U_k M_k^\dagger (y_{\mathcal Q_k}-z_k\mathbf1).
\]
For a norm with dual unit ball $\mathcal B^*$ its worst error is
$\max_{w\in\mathcal B^*}\sqrt{w^\top K w}$. In particular the squared errors for largest-player and Euclidean loss are $\max_i K_{ii}$ and $\lambda_{\max}(K)$. For any design constraints depending only on queried sets, the best deterministic adaptive radius equals the minimum fixed-design radius.
\end{thm}
\begin{proof}
Subtract the observed aggregate. Model the centered vector as $g=bP_L t$, $P_L=I-\mathbf1\mathbf1^\top/L$, the aggregate error as $\tau a$, and query noise as $\sigma e$. The concatenated input over layers has Euclidean norm at most one, and every admissible input has such a representation. The centered observation map $B$ on a layer is
$bR P_L t-\tau a\mathbf1+\sigma e$ with $R$ coordinate restriction. The target map $T$ is $c_k b Vt$ since $V\mathbf1=0$. Hence $BB^\top=M$ and $TB^\top=c_k b^2 U$. The observed data recover the row-space projection. The residual map $T(I-B^\dagger B)$ on the full direct sum has product with its transpose equal to $K$. Norm duality gives the upper bound.

At zero centered observations the entire unit ball in the kernel is possible. Keep the aggregate transcript fixed at zero by setting $h_k=-e_k$. Opposite kernel inputs give opposite target contrasts, so every estimator incurs the asserted error. For an adaptive deterministic procedure follow its all-zero transcript, then use the same two inputs for its final query set. Both reproduce each decision inductively. This proves the lower bound, including for data-dependent stopping at a worst-case budget.
\end{proof}
For $q<L$ or positive aggregate or sample noise the inverse is explicit:
\begin{equation}\label{eq:split}
 K_k=c_k^2 b^2\frac{L k(n-k)}{n(n-1)}P
   -\frac{c_k^2 b^4}{d_0}UU^\top
   +\frac{c_k^2 b^4\zeta}{d_0(d_0+q\zeta)}vv^\top .
\end{equation}
Indeed the full layer is permutation invariant and $\|u_S\|^2=k(n-k)/n$. Inverting the rank-one update gives the stated identity. When all observations are noiseless and complete the error vanishes. In \eqref{eq:split} $v_i$ is the player's degree minus $qk/n$. This last term changes sign at the stated threshold.
\begin{proof}[Proof of Theorem~\ref{th:middle}]
Each squared entry of a middle-layer column is $1/4$, so $K_{ii}=B+Jv_i^2$. For $J\ge0$ one minimizes the largest deviation, attaining the integrality lower bound by complementary pairs. For $J<0$ one maximizes the smallest absolute deviation. At $q=1$ all deviations have magnitude $1/2$. At $q\ge2$ at least one player belongs to some but not all queries by distinctness, giving an upper bound $q/2-1$ on the minimum. The common core realizes only degrees $0,1,q$, attaining the bound. Apply the adaptive assertion.
\end{proof}

\section{Optimal samples at every budget on one layer}
We now allow any $1\le k<n$ and $0\le q\le L$ on one uncertain layer. The following solution uses only degree counts and the distribution of intersection sizes with a test set. In particular the search for the minimax value can be done without listing the coalitions. Write $\alpha=k/n$, $A=c_k^2 b^4/d_0$, $J=A\zeta/(d_0+q\zeta)$ and
\begin{equation}\label{eq:degree}
 F(t)=c_k^2 b^2 L\alpha(1-\alpha)
       -A\{(1-2\alpha)t+q\alpha^2\}+J(t-q\alpha)^2.
\end{equation}
Omit the already solved case of complete noiseless observations. For $0\le h\le n$ let $M_h$ be the sum of the $q$ largest numbers in the multiset
\[
        j\quad\text{with multiplicity}\quad
        \binom h j\binom{n-h}{k-j},\qquad 0\le j\le k.
\]
As usual impossible binomial coefficients vanish.

\begin{thm}[Optimal degree test for all layer sizes and budgets]\label{th:all}
The squared minimax largest-player error is the smallest $z$ passing the following test. Form $I=\{0\le t\le q:t\text{ integral},\ F(t)\le z\}$. Reject the empty set.
\begin{enumerate}
\item If $I$ is an integer interval $[l,u]$, accept if and only if $l\le q\alpha\le u$. Use degrees differing by at most one.
\item Otherwise $I=[0,l]\cup[u,q]$ on the integers. Accept if and only if for some $0\le h\le n$,
\begin{equation}\label{eq:tails}
       M_h\ge hu,\qquad qk-M_h\le(n-h)l .
\end{equation}
Take $q$ sets with largest intersection with a fixed $h$-set. Balance degrees separately inside and outside that set, preserving all intersection sizes.
\end{enumerate}
The test includes deterministic adaptive experiments. For rational squared scales, the value and a description of the two groups can be computed in polynomial bit complexity in $n$ and the scale lengths, even for $q$ given in binary. The sample itself can be constructed in time polynomial in $n$ and $q$.
\end{thm}
\begin{proof}
By \eqref{eq:split}, a player of degree $t$ has squared radius $F(t)$. The sublevel sets have the stated forms since $F$ is quadratic. In one interval the average degree is necessary. For sufficiency start with any $q$ distinct sets. For two players of degrees differing by at least two, interchange them in a selected set containing only the higher player, choosing the set so the result is absent. Such a choice exists since otherwise the swap map injects all sets containing only the higher player into the sets containing only the lower one. This decreases the squared degree sum by at least two. The final degrees straddle the average by rounding.

In the second case let $h$ players have degrees at least $u$. The total incidence on them is bounded above by $M_h$ and below by both right requirements in \eqref{eq:tails}. Conversely, realize $M_h$ by the prescribed ordering. Perform the preceding switches only within the two groups. All intersection sizes are unchanged. In a nonempty high group the minimum degree becomes $\lfloor M_h/h\rfloor$ and in a nonempty low group the maximum becomes $\lceil(qk-M_h)/(n-h)\rceil$. These suffice by \eqref{eq:tails}. The all-zero transcript in Theorem~\ref{th:error} gives the adaptive conclusion.

The search can use the $q+1$ possible values $F(t)$. To avoid their enumeration, clear the three rational coefficients by a common denominator and binary search for the least feasible integer numerator. Bounds follow from the sum of the absolute coefficient contributions at $q$. Find the sublevel endpoints by integer bisection on either side of the quadratic vertex, treating a linear function directly. The $M_h$ use at most $k+1$ binomial blocks each. All these integers have polynomial bit length. Enumerating sets in the winning blocks takes polynomial time per set, and balancing uses at most $n q^2$ switches.
\end{proof}

\clearpage
\begin{cor}[All middle-layer budgets below threshold]\label{cor:allmiddle}
For $n=2k$ and $\zeta<0$ in the nonsingular case, the squared minimax error is $B+JD_*^2$, where
\[
 D_*=\max\left(0,\ \max_{1\le h\le k}\min\left\{
 \left\lfloor M_h/h\right\rfloor-q/2,\
 q/2-\left\lceil(qk-M_h)/(n-h)\right\rceil\right\}\right).
\]
\end{cor}
\begin{proof}
A positive minimum deviation from $q/2$ requires both groups. Complementing every sampled coalition reverses the groups, so the high group may be taken of size at most $k$. Apply \eqref{eq:tails} to the largest achievable deviation. If none is positive the minimum deviation is zero for every design.
\end{proof}

For $n=8$, $k=4$, $q=10$, the four values of $M_h$ for $h=1,\ldots,4$ are $10,20,25,31$. The best minimum deviation is two at $h=3$ or $4$ (the low degrees for $h=3$ average three). Thus the squared gain over equal degrees is $-4J$, beyond the common-core range. The test in Theorem~\ref{th:all} also works for any identical per-player loss whose admissible degrees at each threshold are an interval or two end intervals.

\section{Cyclic and pair-balanced optima}
\begin{thm}[Simultaneous designs above the threshold]\label{th:cyc}
Suppose $\zeta_k\ge0$ on all uncertain layers. For prescribed counts $q_k$, the squared largest-player loss is at least
\begin{equation}\label{eq:bound}
  \mathcal R=\sum_k \frac{c_k^2 k(n-k)}{n^2}
                \left(b_k^2 L_k-\frac{b_k^4}{d_{0,k}} q_k\right).
\end{equation}
Every sample with equal degrees on each layer attains it, including unions of complete cyclic orbits. The squared Euclidean loss is at least $n\mathcal R/(n-1)$, attained when each sample has equal degrees and equal pair counts. These bounds hold for deterministic adaptive samples.
\end{thm}
\begin{proof}
Drop the positive last term in \eqref{eq:split} and take trace. This gives $n\mathcal R$ using the fixed column norms. The largest diagonal dominates its average and the largest eigenvalue dominates trace divided by $n-1$ since $K\mathbf1=0$. Equal degrees give $v=0$ and constant diagonal of $UU^\top$. Equal pair counts make this matrix scalar on $\mathbf1^\perp$. Theorem~\ref{th:error} handles adaptation.
\end{proof}
Equal degrees can always be realized if $n\mid qk$. Start with any $q$ distinct $k$-sets. If degrees differ by at least two, a set containing the higher player and missing the lower can be switched without duplication: otherwise all its swaps already occur and the higher degree is no larger. Each switch decreases the integer sum of squared degrees. At termination integrality forces equality. For prime power $n$, orbits under the affine group on the finite field give equal pair counts by double transitivity. For prime $n$ these are unions of cyclic orbits.

\begin{cor}[Allocation across layers]\label{cor:alloc}
For unit query prices order layers by decreasing
$g_k=c_k^2 k(n-k)b_k^4/(n^2d_{0,k})$.
Fill each to capacity before going to the next. If the partially filled layer $k$ has $n\mid q_k k$, the resulting balanced construction is minimax for largest-player error among all allocations. Otherwise rounding its count down to the preceding multiple of $n/\gcd(n,k)$ loses less than $ng_k/\gcd(n,k)$ in squared error against the lower bound. For fixed counts with no divisibility, a design with degrees differing by at most one in each layer is obtained by the same switches.
\end{cor}
\begin{proof}
Each extra query reduces the lower bound by $g_k$. An exchange proves the greedy rule. The preceding construction attains it at divisible counts and rounding discards fewer than the indicated number of queries.
\end{proof}

\section{Identifiability, submodularity and other aggregates}
\begin{prop}[When the radius vanishes]\label{pr:id}
For unrestricted means and $b_k>0$, a layer contributes zero error for the full Shapley vector precisely when its point queries are noiseless and either all $L_k$ points are queried or $L_k-1$ are queried with noiseless average. Every uncertain layer must pass this test.
\end{prop}
\begin{proof}
Two omitted coalitions allow opposite perturbations with nonzero Shapley difference because their incidence columns differ. A single omission with noisy mean allows a change just at that coalition, hidden by a change of aggregate error. With positive point noise hide any small mean-zero perturbation by compensating at the sampled points. Each construction can be scaled into the model ball. Conversely one missing value follows by subtraction from the known total. The summands of $K$ are positive semidefinite.
\end{proof}

The lower bounds concern a distribution-free class of games. They also hold with a submodularity restriction. Indeed choose baseline means $h^0_j$ satisfying
\[
 2h^0_j-h^0_{j-1}-h^0_{j+1}>4\max_k(b_k+\tau_k),
 \qquad 0<j<n .
\]
At fixed endpoints these exist by adding a large multiple of $j(n-j)$. Use aggregate transcript $h^0_k$ and query transcript $h^0_{|S|}$ in the lower bound. Each entry changes by at most $\max_k(b_k+\tau_k)$, so all elementary square slacks stay positive. For prescribed means take $\tau=0$ and the same argument applies on any profile with those margins. Thus even the improvement from an unbalanced core can occur entirely within submodular games.

\begin{prop}[Linear aggregates and constrained perturbations]\label{pr:block}
Let games be $f_0+Dz+Hh$ with $\|z\|^2+\|e\|^2\le1$, free $h$, and target $Tz$ after subtracting its known constant part. Assume the target annihilates the nuisance columns $H$. Observe
$LDz+LHh+Be$ after baseline subtraction, where $L$ may combine size averages, block sums and individual queries. Let $\Pi$ project off $\mathrm{ran}(LH)$, $C=\Pi[LD\ B]$ and $R=[T\ 0]$. Then the minimax error matrix is
\[
                       R(I-C^\dagger C)R^\top .
\]
Identifiability is equivalent to $\ker C\subset\ker R$. The minimum over allowed fixed lists is still optimal among deterministic adaptive procedures with the same set constraints and noise coordinates indexed by possible observations.
\end{prop}
\begin{proof}
Project the observations and return $RC^\dagger$ applied to the result. On the opposite kernel inputs the unprojected data can be canceled by suitable nuisance values. This gives the same upper and lower bounds as in Theorem~\ref{th:error}, including the baseline adaptive transcript.
\end{proof}
For a given submodular size profile, Theorem C of \cite{A} provides columns for $D$: centered arrays on free layers and common additive player contrasts on the linked layers. With no free means, set $H=0$. A sufficiently small ball about a relative interior game in these coordinates stays inside the profile by finiteness of the defining inequalities. Proposition~\ref{pr:block} then evaluates each noisy aggregate design on this neighborhood, including the directions shared by several layers. This application is local to that ball. The earlier noiseless query count uses the entire affine hull.

\end{document}